\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,booktabs,array}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Cycle-rank bounds for Hamilton path repair in pentagonal truncations},
pdfauthor={Peiwei Wu and Qian Peng},
pdfsubject={Combinatorics and graph reconfiguration},
pdfkeywords={Hamilton path, Posa rotation, cycle rank, pentagonal truncation, cyclic Haar graph}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newcommand{\F}{\mathbb F}
\newcommand{\op}{\Omega}
\title{Cycle-rank bounds for Hamilton path repair in pentagonal truncations}
\author{\href{https://orcid.org/0009-0008-3096-1669}{Peiwei Wu}\qquad
\href{https://orcid.org/0009-0009-2486-2485}{Qian Peng}\thanks{Corresponding author.}}
\date{December 2, 2026}
\begin{document}
\maketitle
\begin{abstract}
Can a path that misses one vertex of a cubic graph be extended using
endpoint rotations and a single two-edge exchange? We study prescribed paths in the
pentagonal truncations of cyclic Haar graphs with five matching offsets
forming a subgroup of prime-field units. For every reverse-normal path
whose strict tail occupies a quotient subgraph of cycle rank at most six,
rotations at either end and at most one exchange of at most two edges suffice.
The rank bound is independent of the number of occupied pentagons.
At rank six a putative obstruction has six attainable blocks on a cycle.
Two ways around this cycle give complementary matching-edge sets. In the
resulting pair of path orders, every corridor between the six blocks has
the same connections at its ends. We prove that repairs lift through
arbitrarily long corridors. A finite computation leaves forty cases, and
the matching offsets exclude them all.
\end{abstract}

\section{The path to be repaired}

A Hamilton cycle already gives a path through all vertices of a graph.
But suppose a particular path through all but one vertex is prescribed.
Which moves suffice to insert the omitted vertex starting from that path?
A P\'osa rotation changes the endpoint of a path while preserving its
vertex set~\cite{posa}. Even rotations at both ends can leave a nearly
spanning path trapped in a Hamiltonian cubic Cayley
graph~\cite{traps}. We allow one additional move that can change two
edges simultaneously. The theorem below gives a sufficient condition
for repair in an infinite family with known Hamilton cycles~\cite{tenprime}.

\paragraph{The host.}
Let $p\equiv1\pmod5$ be prime and let $r$ have order five in
$\F_p^\times$. The bipartite graph with vertices $L_x,R_x$ for
$x\in\F_p$ and edges $L_xR_{x+r^j}$, $j\in\mathbb Z/5\mathbb Z$, is
our \emph{quotient}. Replace each vertex by a pentagon, or \emph{block},
whose five vertices (its \emph{ports}) have cyclic order $0,1,2,3,4$.
The edge with offset $r^j$ joins the two ports with label $j$.
The resulting graph $G$ is cubic and has $10p$ vertices. We call its
intra-block edges \emph{rim edges} and write $v^*$ for the unique matching
neighbour of a port $v$. Following two different offsets in opposite
directions moves the left address by a nonzero element of $\F_p$, so $G$
is connected. Translation of addresses, multiplication by $r$ with a
cyclic shift of labels, and the interchange $L_x\leftrightarrow R_{-x}$
act transitively on its vertices.

\begin{definition}[Starting path]\label{def:start}
Let $h$ be the omitted vertex. Number the ports of its partner's block
$F$ cyclically as $H_0,\ldots,H_4$ with $H_0=h^*$; call $F$ the
\emph{shield}. Choose $f\in\{H_2,H_3\}$. Number the ports of the block
$D$ of $f^*$ cyclically with $D_2=f^*$; call $D$ the \emph{gate}. These
local numberings may run in either direction and need not agree with the
global matching labels. A \emph{reverse-normal path} is a path
\[
                    P=K\,D_2D_3D_4\,R
\]
that visits every vertex except $h$ exactly once, where $K$ starts at
$D_0$ and ends at $D_1$, and $R$ is nonempty.
Its \emph{strict tail} is $R$. Let $O$ be the set of blocks that $R$
visits, and let $J$ be the quotient subgraph \emph{induced} by $O$.
\end{definition}

The successive blocks along $R$ show that $J$ is connected. In
particular its cycle rank $\beta=|E(J)|-|O|+1$ counts independent cycles.
Every quotient edge between occupied blocks contributes to $\beta$,
including edges that $R$ never traverses.

\paragraph{Allowed moves.}
From $v_0\ldots v_k$, a right rotation using the chord $v_jv_k$ with
$j<k-1$ gives $v_0\ldots v_jv_kv_{k-1}\ldots v_{j+1}$.
Reversing the ordering gives the corresponding left rotation.
An \emph{exchange of size at most two} replaces a path by another path
on the same vertices, removing at most two of its unoriented edges.
The two paths have equal numbers of edges, so the same bound holds for
insertions. A \emph{repair} consists of any number of rotations at either
end, at most one such exchange, and further rotations at either end,
until one endpoint is adjacent to $h$.

\begin{theorem}\label{thm:main}
In every graph $G$ defined above, each reverse-normal path with
$\beta\le6$ admits a repair. Appending $h$ then gives a Hamilton path.
\end{theorem}

\paragraph{Why rank six is different.}
Earlier work gave the same conclusion for $\beta\le5$~\cite{rankfive}.
Its degree count rules out a six-cycle of attainable blocks at rank five.
At rank six that six-cycle uses \emph{exactly} the available degree
budget. This equality is the starting point here. First, following the
free endpoint around the cycle in the two directions produces two orders
of the same tail. Second, comparing those orders allows us to suppress
paths of unrestricted length between the six blocks. Suppression is useful
only if the resulting moves can be made in the original graph without
spending a second exchange. Section~\ref{sec:corridors} proves this lifting
step. Section~\ref{sec:finite} treats the finite configurations that remain.
\section{Two openings on an attained hexagon}
We give the reduction as a contradiction. The cases $\beta(J)\le5$ and
$p=11$ follow from \cite{rankfive,exchange}, respectively. Hence assume
$\beta(J)=6$, $p\ne11$, and that $P$ fails to repair. For these primes
the bipartite quotient has no four-cycle \cite{rankfive}.
On the rooted tail $T=D_4 R$, use rotations fixing $D_4$, with
the shield--gate edge $fD_2$ absent at every step as in \cite{rankfive}. Let $S$ be the
blocks attained by its free endpoint. A port is \emph{resident} if it belongs to the vertex set of $T$;
a matching partner can be resident even when the matching edge is absent
from the current path. Say an ordinary attained block
(one other than the shield) is \emph{sparse} if all its ports occur in
$T$ and at most three of their matching partners are resident, and \emph{saturated} if all five matching partners are resident. Write $Y$ for the block containing $D_4^*$. The vertex weights
\[
       w(C)=\deg_J(C)+{\bf1}_{C=Y}-2,\qquad
       \sum_{C\in O}w(C)=2\beta(J)-1=11
\]
measure the matching choices available to rotations.

\begin{lemma}\label{lem:hex}
$S$ induces a chordless hexagon through $F$. It has $k$ sparse and $k$
saturated vertices with $0\le k\le2$. The weights at $F$, at a sparse
vertex, at a saturated vertex and at any other ordinary vertex of this
hexagon are respectively $1,1,3,2$. Every other occupied block has weight
zero. The rooted tail has two attainable orders ending at $f$ whose usage
bits on the six sides are complementary.
\end{lemma}
\begin{proof}
Here are the counting and rotation arguments behind the structural reduction.
We use the departure and packing lemmas of \cite{rankfive}. A crossing
between attained blocks toggles the matching edge crossed, with other
matching edges preserved. Each ordinary block can depart to two distinct
neighbours. A sparse block has two fixed departure ports, and both of their
edges are absent on arrival. A nonsaturated ordinary block can prepare a
departure which gains a matching edge.

For clarity, if $s=|S|$ and $b$ counts the nonsparse sites (including
$F$ if attained), the packing bounds give $s\ge6$, $b\ge3$,
$s-b\le\binom b2$ and $s+b\le2\beta$. The pair bound assigns to
each sparse site its two nonsparse departure blocks. Two equal pairs
would form a quotient four-cycle. At $\beta=6$ these inequalities give
$s\le8$: if $s\ge9$, then $b\le3$ and the pair bound gives $s\le6$. If $F$ is unvisited, writing $b$
for the number of nonsparse sites gives $|S|+b+2\le12$ and
$|S|\le b+\binom b2$. Thus the attained graph is a chordless hexagon
containing a sparse site. Traversing the cycle from that site toggles
each of its own two incident edges, whereas both must be absent at both
arrivals. If $|S|=8$, the packing bounds force four sparse sites and four
nonsparse sites. The former have four distinct pairs of nonsparse
destinations, each pair on a single shore. Thus all four nonsparse sites
are on the same shore. A gain from any of the three ordinary nonsparse
sites would arrive at a sparse site, which cannot reverse a gain. These
three sites are therefore saturated. Together with the four sparse sites
they demand weight at least $3\cdot3+4=13$.

For $|S|=7$, the hexagon has one leaf, necessarily $F$. Its attachment
$U$ has three crossing ports, so is nonsparse. Label the hexagon cyclically
from $U$ as site 0. At an arrival at site 1 write $x_0,\ldots,x_5$ for
the side bits in cyclic order, side $j$ joining $j$ to $j+1$ modulo 6.
Follow the arc from 1 through 5. Set $q_0=x_0$ and $q_j=1-x_j$ for
$1\le j\le5$. The arrival test gives
\[
                  w(j)\ge 2+q_{j-1}-q_j \quad (1\le j\le5).
\]
A drop requires a saturated site because both side edges are present, and
weight one requires a rise because a sparse site has both absent. Summing
and using $w(U)\ge2$ forces $w(U)=2$, $w(F)=0$ and $x_0=x_5=0$.
Taking the reverse arc transfers the same constraint to arrivals at site
5. A gain from $U$ to either cycle neighbour now violates its arrival
constraint. A gain to $F$ requires all three of its shield partners
resident, giving $w(F)\ge1$. This excludes the leaf.

The six-site case contains $F$. Three sparse sites would alternate and
would give $F$ two sparse neighbours, excluded by the shield-neighbour
lemma of \cite{rankfive}. Here is how equality determines the weights. Follow the
long arc from site 1 to $F$ as above. At the two final arrivals the
used shield-side pairs are $(1-x_0,x_5)$ and $(x_0,1-x_5)$.
The shield arrival patterns are comparable by inclusion~\cite{rankfive},
so $q_0=q_5$. Each sparse site gives a rise in
$q_0,\ldots,q_5$ and each fall requires a saturated site. There
are equally many rises and falls. Hence the number of saturated
sites is at least the number of sparse sites. At the two arrivals
the shield's used sets differ, forcing $w(F)\ge1$. Relative to
baseline two at each of the five ordinary sites, sparse sites can
save one unit each and saturated sites cost at least one extra.
These bounds already consume all eleven units. Equality forces the
stated profile, including zero weight away from the hexagon. The full path-level
implications are proved in the Lean modules \texttt{SixResidual} and
\texttt{SixWeightProfile} \cite{source}.

Label $F$ as site 0. From the same attainable order at site 1, follow each
of the two arcs to $F$. The arcs partition the six sides and each crossing
toggles its own bit. At either arrival the shield signature permits a
matching-preserving change of the tip to $f$. Hence the resulting orders
have opposite bits at every side.
\end{proof}

\begin{figure}[ht]
\centering
\setlength{\unitlength}{1mm}
\begin{picture}(78,31)
\put(8,15){\circle*{1.5}}\put(23,26){\circle*{1.5}}
\put(51,26){\circle*{1.5}}\put(66,15){\circle*{1.5}}
\put(51,4){\circle*{1.5}}\put(23,4){\circle*{1.5}}
\linethickness{0.8pt}\qbezier(8,15)(15.5,20.5)(23,26)
\linethickness{0.35pt}\qbezier(23,26)(37,26)(51,26)
\qbezier(51,26)(58.5,20.5)(66,15)
\qbezier(66,15)(58.5,9.5)(51,4)
\qbezier(51,4)(37,4)(23,4)
\qbezier(23,4)(15.5,9.5)(8,15)
\put(2,15){\makebox(0,0){$F$}}\put(23,29){\makebox(0,0){$B_1$}}
\put(51,29){\makebox(0,0){$B_2$}}\put(72,15){\makebox(0,0){$B_3$}}
\put(51,1){\makebox(0,0){$B_4$}}\put(23,1){\makebox(0,0){$B_5$}}
\end{picture}
\caption{The two openings start with the same order at $B_1$. One uses
the single side $B_1F$; the other uses the five remaining sides.
Exactly one of the two routes toggles each matching edge of the hexagon.}
\label{fig:hex}
\end{figure}

The varying ports at the shield are $H_1,H_4$, and their bits coincide
at each opening. Choose the opening in which both are zero. After reflecting
the local coordinates if necessary, take $f=H_2$. Both orders, preceded by
$D_2D_3$, close to a tail cycle $B$ via $fD_2$. The complementary prefix
$K$ closes via $D_0D_1$ to a cycle $A$. A prefix of only two vertices would leave every block except $D$
occupied. In that case $J$ would have $2p-1$ vertices and $5p-5$
edges, giving $\beta=3p-3>6$.
The cycles $A,B$ span $G-h$ and have an initial bridge $D_1D_2$.
The adjacent prefix openings allow rotations to use $D_0D_4$ as bridge
as well. The gate bridge change is given in the double-cycle construction
in \cite{source}.

\section{Six corridors of arbitrary length}\label{sec:corridors}
Call the six blocks of $S$ \emph{marked}. A corridor in the proof is a
path in the augmented \emph{quotient}; a run is an interval of
consecutive \emph{vertices} in one pentagon along an opened tail cycle.
We first derive the corridors and then explain how to simulate path moves
inside their runs.
$Y$ and $F$ are distinct neighbours of $D$ on the same shore. If $Y$
were on the hexagon they would also share a neighbour there, giving a
four-cycle. Adjoin to $J$ the vertex $D$ and just the edges $DY,DF$.
Now each unmarked block (outside the hexagon) and $D$ has degree two.
At each block visited by $B$ a positive even number of matching edges is
used. Hence both edges at any unmarked block are used. Every non-side edge has a degree-two endpoint, since there is
no chord between marks and the quotient is simple. Hence all non-side
edges of this augmented quotient are used in both tail cycles.

The block of $h$ cannot be marked, since a marked neighbour at $H_0$
would be a side, whose port at $F$ is 1 or 4. If it were unmarked and
occupied, the forced matching edge $H_0h$ would visit $h$.
All five ports of each marked block occur in the tail by the attained-block
lemma. There are respectively one, three and two exterior matching ports
at a sparse, saturated and remaining marked block, including the shield's
edge $fD_2$. Thus twelve exterior ports pair into six \emph{corridors}.
A corridor can return to its starting block. Every ordinary corridor
contains an unmarked block, and the gate corridor starts at $f$, passes
through $D$ and $Y$, and continues to a mark.

The side bits obey an odd parity at precisely the sparse and saturated
marks. Their two possible global masks are complementary. A saturated
mark has two runs of lengths two and three, since a single port cannot
use two matching edges. For a fixed mask write $s_j$ for matching-edge
usage and $u_j$ for usage of the rim edge $j,j+1$. At port $j$,
\[
                u_{j-1}+u_j=d_j-s_j ,
\]
where $d_j=2$ for present ports and zero for the others. Two solutions
differ by alternating signs around an odd cycle, so agree. The forced
exteriors and these equations on unmarked blocks show that both openings
use the same corridor pairing.

\paragraph{What contraction does to a rotation.}
For the search, represent an opened prefix cycle $A$ by one auxiliary
vertex $\op$. A contact with $\op$ denotes a physical edge to some
vertex of $A$. The remaining word is the tail, anchored at its first
vertex. A pivot within this word gives an ordinary rotation. A pivot at
$\op$ reverses the entire word; two physical rotations suffice.
Indeed, write the lifted path as
\[
  a_0\ldots a_m\mid b_0\ldots b_t ,
\]
where $a_ma_0$ closes the prefix cycle. If the new contact is $b_ta_j$,
rotate the right endpoint about $a_j$. The resulting ordering is
$a_0\ldots a_j\; b_t\ldots b_0\;a_m\ldots a_{j+1}$. Rotate the
left endpoint about $a_m$ using $a_0a_m$. Up to reversal the prefix
is now $a_{j+1}\ldots a_m a_0\ldots a_j$ and the tail is
$b_t\ldots b_0$, as required. The contact vertex $a_j$ is different
from $a_m$, since the latter already uses its two cycle edges and its
bridge to $b_0$. This argument works after any number of earlier flips.

Each unmarked block on a corridor contributes one rim run. With one
entry and one exit there are two, three, four or five vertices in the
run. For a partial run both endpoints have an unused rim edge to $A$.
An interior port has an unused matching edge to $A$, subject to the
gate exception below. In a full pentagon the unused rim edge joins the
two ends and all three interior ports have matching contacts, again
subject to that exception. Indeed the augmented quotient accounts for
all edges between occupied blocks, and the hole block lies outside it.
The only other tail vertices available for an unused matching edge
belong to $D$. The two used matching edges at $D$ meet $D_2$ and $D_4$,
leaving only $D_3$ to consider.
\begin{lemma}\label{lem:lift}
A stretch of such normal runs can be replaced in a search by one vertex
with two boundary edges and one root contact. Its rotations lift. An exchange
of size at most two also lifts at the same cost provided it preserves the
first tail vertex and, if that vertex represents a run, its exit edge.
\end{lemma}
\begin{proof}
First replace one virtual vertex by a single run $0,\ldots,m-1$ with
neighbours $a$ on the left and $b$ on the right. An interior visit uses
the long path in the needed orientation. At the anchored (first) vertex
use the long path when $m<5$. For a full block with exit to $a$ use
$1,2,3,4,0$ and with exit to $b$ use $3,2,1,0,4$. The start is a root
contact in both cases. At a free endpoint we may use the long opening or
the contact opening, which in a full block differ by one tip rotation.

A cut next to the run can now use its long opening. A flip at $\op$
uses its contact opening and yields the appropriate anchored opening
when the tail is reversed. An interior virtual vertex uses both of its
boundary edges, so cannot serve as a nontrivial pivot from the free end.
The remaining case is a pivot at the first tail vertex, initially exiting
to $a$, with free tip $b$. The following successive pivots switch the
exit to $b$ and reverse the entire exterior word from $a$ to $b$.
\[
\begin{array}{c|l}
 m & \text{pivots in order}\\ \hline
 2 &1,\op,0\\
 3 &2,\op,1,\op,0\\
 4 &3,\op,2,\op,1,\op,0\\
 5 &4,1,\op,2,\op,3,0
\end{array}
\]
These are path identities for an arbitrary exterior word, checked in
\texttt{SocketLift}. Reflection gives the other orientation.
Repeated replacement by a two-vertex contacted path creates any desired
chain of contacted vertices. Substituting physical runs then lifts a
whole stretch.

Immediately before an exchange put each free cell in its long opening.
Both path orders can use the same internal unoriented edges for every
nonanchored cell, even if its orientation reverses. The anchored cell
retains its exit, so its cap and actual bridge are unchanged. The prefix
opening is unchanged as well. Thus every changed edge corresponds to one
physical edge, and the same argument applies at each stage of substitution.
\end{proof}

The possible exceptional contact is the matching edge from $D_3$ to an
internal port of an unmarked run. The square-free quotient prevents a
second marked neighbour of $D$ on the shield shore of the hexagon. If the
edge remains in the tail, we retain its actual run and chord. The length
is three, four or five. The calculation allows every interior position
and optional stretches of normal runs on either side. On the first
corridor a normal piece precedes the defect, since $Y$ already meets
$D$ through $D_4$. A coarser test may leave the defective corridor
\emph{opaque}, using neither a root contact there nor a contact at $D_3$.
Such a cell cannot become the anchored tail vertex. Both starting
openings have a physical gate vertex first, and a flip placing the
free cell first would require a contact there. Exchanges fix the first
vertex. The opaque path can therefore always be expanded in its long
opening in either orientation.

\section{Enumeration and arithmetic exclusion}\label{sec:finite}
We describe the finite proof in enough detail to specify its input and its
acceptance test. The source archive includes the detailed tables and a
driver that regenerates them from the definitions \cite{source}.
In the absence of sparse sites all six side bits are zero in the chosen
opening. With the shield fixed there are $5!6^5=933\,120$ labelled layouts.
Protected rotations dispose of $915\,216$ layouts. In the clean model the
remaining $17\,904$ repair, including $2\,468$ requiring the exchange
in the scripts found. Testing each remaining layout with a designated
opaque corridor gives $107\,424$ pairs, of which $102\,317$ repair in
this smaller model. The remainder expand into $64\,548$ cases, all repaired.

For $k=1,2$, choose the sparse and the equally numerous saturated sites.
By local dihedral symmetry at each ordinary site the left side port can
be fixed at 0 and the right at 1 or 2. Try each allowed exterior subset
and solve the rim equations under both side masks. Retain exactly six path
pieces ending at exterior ports, with no separate cycle. In the chosen
opening fix the shield piece from port 3 to port 2. Ordering and orienting
the other five pieces lists all pairings closing this opening to one
cycle. Require the other opening also to close to one cycle. Table~\ref{tab:counts}
records the counts with multiplicity of these normalized descriptions.
\begin{table}[h!]
\centering\small
\begin{tabular}{lrr}\toprule
Stage & One sparse site & Two sparse sites\\ \midrule
Local patterns &1,080&360\\
Oriented orders &4,147,200&1,382,400\\
Both openings close &1,779,200&547,200\\
Remain after protected rotations &37,456&3,892\\
Repair with all corridors opaque &15,672&774\\
Pass to contact tests &21,784&3,118\\ \bottomrule
\end{tabular}
\caption{Sparse configurations before the searches using prefix contacts.}
\label{tab:counts}
\end{table}

For example, the $4,147,200$ orders in the first column are
$1,080\cdot5!\cdot2^5$. Keeping oriented descriptions with
multiplicity avoids any need for an isomorphism test.

The protected-root test can stop at $H_0$, at an ordinary exterior contact,
or on reaching an unmarked block. At $H_0$ there is an immediate extension.
At an ordinary contact the exposed port has a matching neighbour
outside the rooted tail, and their edge differs from $fD_2$. The
resulting usable growth step gives repair of the original path by the
protected-tail contact lemma (\texttt{adverse\_tail\_contact}
in \texttt{AdverseStrictTail},~\cite{exchange}). Reaching an unmarked
block contradicts the definition of $S$. Up to the first stop an internal corridor
token has both boundary edges in use and cannot supply a nontrivial
pivot from the tip. For the remaining layouts the search tries clean
corridors and a designated defective corridor. Starting from an available
gate opening, it computes the rotation orbit, tries the reconnections of
up to three intervals after at most two cuts, and follows rotations again.
A successful exchange preserves the vertex set, the first vertex and
the required first exit of Lemma~\ref{lem:lift}. A script reaching $H_0$
exposes an edge to $h$. Failure in the opaque model triggers expansion
of the affected run as described above.

There remain two clean and 38 expanded cases, on five distinct marked
cores. For $p\notin\{11,31,41,61\}$ the opposite sides of every quotient
hexagon have equal colours by the cyclotomic calculation of \cite{rankfive}.
None of the five cores has a compatible sequence of adjacent and
nonadjacent turns. For $31,41,61$ the final calculation tries all four
multipliers, the local port orientations compatible with the shield, and
both gate orientations. Translation fixes the shield address. Interchanging
shores and negating addresses fixes its shore. Moving the colour origin
rescales addresses, and reflection exchanges $r$ with its inverse.
For each assignment the exterior ports determine their first neighbouring
blocks. Sixteen assignments survive closure and the gate conditions.
Fifteen violate a required neighbour, degree or corridor pairing.
One can see the arithmetic behind the test directly. For a word of
hexagon side colours $c_0,\ldots,c_5$, closing at the starting address
requires $\sum_{j=0}^5(-1)^j r^{c_j}=0$ in $\F_p$. This fixes the six
addresses by partial sums once the first address and shore are chosen.
The matching neighbour at each exterior port is then fixed as well.
The last surviving assignment has $p=31$, $r=2$ and colour word
$(4,1,2,0,4,1)$. In fact the hexagon is
\[
 L_0,\ R_{16},\ L_{14},\ R_{18},\ L_{17},\ R_2,\ L_0,
\]
as one verifies by adding and subtracting successive powers of $2$
modulo 31. Its gate is $R_4$. The surviving gate orientation has
global colour 1 at $D_3$, so the defective block is $L_{4-2}=L_2$.
Both residual rows require that block to follow $B_2=L_{14}$ directly
on its corridor. There is no edge between two left-hand blocks. Every possible failure has been excluded,
which proves Theorem~\ref{thm:main}.

\section{Verification and sources}
From the repository in~\cite{source}, run
\begin{quote}\small\ttfamily
cd verification\\
python3 -B papers/rank-six/verify\_rank\_six.py
\end{quote}
with Python 3.9 or later and a C++17 compiler. The driver regenerates the
layouts, the rotation and exchange tables, and the exceptional-prime
checks. The release documents which components are verified independently
in Lean 4. These include the physical six-block reduction, complementary
openings, the nonsparse clean cover, local rotation identities and the
arithmetic exclusion on the residual input. For the Lean components use
the pinned Lean~4.19.0 toolchain and the separate driver
\texttt{papers/rank-six/verify\_lean.py}. The written proof supplies
the passage from an arbitrary original path to the enumerated layouts
and the lifting argument through arbitrary corridors. The sparse searches
and the full defective-corridor enumeration are checked by executable
programs. Together these steps constitute the computer-assisted proof
of Theorem~\ref{thm:main}. A repair theorem uniform in both $p$ and the strict-tail cycle rank
remains open.

\paragraph{Author contributions and use of AI.}
Peiwei Wu and Qian Peng pursued the rank-six repair question arising from
their previous rank-five work. They used Codex to develop the mathematical
reductions, implement the finite searches, write and test the Lean
components, and draft and revise the manuscript.

\end{document}